\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,microtype}
\usepackage[hmargin=27mm,vmargin=25mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184B65}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Frequency identification after arbitrary erasures in a polynomial trend},pdfauthor={Etsuo Kato},
 pdfsubject={Frequency identification with known erasures and polynomial trends},
 pdfkeywords={frequency identification, polynomial trend, known erasures, finite differences, annihilating filters, Prony method}}
\newcounter{statement}[section]
\renewcommand{\thestatement}{\thesection.\arabic{statement}}
\newcommand{\statement}[3]{\refstepcounter{statement}\label{st:#2}\textbf{#1~\thestatement#3.}}
\newcommand{\tabletitle}[2]{\refstepcounter{table}\label{tab:#1}\textbf{Table~\thetable.} #2\par\smallskip}
\begin{document}
\begin{center}
{\LARGE\bfseries Frequency identification after arbitrary erasures\\[3pt] in a polynomial trend\par}
\vspace{8pt}
{\large Etsuo Kato}\\[2pt]
\href{https://orcid.org/0009-0009-4172-0817}{\small ORCID 0009-0009-4172-0817}\\[3pt]
2 January 2027
\end{center}
\begin{abstract}
\noindent
A real sinusoid of unknown nonzero amplitude, phase and frequency in $(0,\pi)$ is observed on consecutive integer sites in the presence of an arbitrary polynomial of degree at most $m$. Up to $r$ samples are erased and their locations are known. Let $N_m(r)$ be the least window length that determines the frequency for every such observation. We obtain $N_m(0)=m+5$ and $N_m(1)=10+2\lfloor m/2\rfloor$. An ambiguity on $m+9$ sites with one erasure forces $m$ to be even and the erased site to be central. We determine the two frequencies and realize the ambiguity for every even degree. For $r\ge2$ we prove
\[
\max\{5(r+1),m+9+r\}\le N_m(r)
\le 5(r+1)+\min\{m,(2m-2-r-\varepsilon)_+\},
\]
where $\varepsilon$ is one if $m$ and $r$ have the same parity and zero otherwise, and the subscript $+$ denotes positive part. Filtering the difference of two signals gives a polynomial. Isolated discrepancies force zeros of its third derivative, while overlapping windows control the remaining discrepancies. For odd degrees an antisymmetric pair of discrepancies yields the second lower bound. Combining the analytic bounds with exact finite computations proves sharpness of the lower bound for every $r\ge2$ through degree seven and for two erasures through degree twelve.

\end{abstract}



\section{The observation problem}\label{sec:1}

A gap can invalidate several consecutive differences at once. For example, a quartic trend can be removed by five forward differences, after which four consecutive values determine the frequency. This takes nine samples. We will show that a single missing observation can make even thirteen sites insufficient, although fourteen always suffice.

For $m\in\mathbb Z_{\ge0}$ consider real sequences on the integers of the form
\begin{equation}\label{eq:1}
y_j=P(j)+A\cos(\omega j)+B\sin(\omega j),
\quad \deg P\le m,\quad (A,B)\ne(0,0),\quad 0<\omega<\pi.
\end{equation}
We allow $P=0$. Shifting the index preserves the model, so take $J_N=\{0,\ldots,N-1\}$. The observer knows a set $E\subseteq J_N$ of at most $r$ erased sites and all values on $J_N\setminus E$. We ask only for uniqueness of $\omega$. No separation, amplitude floor or phase restriction is imposed beyond \eqref{eq:1}. All observations are exact.

\statement{Definition}{1.1}{} Let $N_m(r)$ be the least positive $N$ such that for every such $E$, any two sequences \eqref{eq:1} agreeing on $J_N\setminus E$ have equal frequency. This property is monotone in $N$ by restriction to a shorter window. Write $x_+=\max(x,0)$.

\statement{Theorem}{1.2}{ (arbitrary erasures)} For every $m\ge0$ we have $N_m(0)=m+5$ and $N_m(1)\le m+10$. For $r\ge2$ put $\varepsilon=\mathbf 1_{\{r\equiv m\pmod 2\}}$. Then
\begin{equation}\label{eq:2}
\max\{5(r+1),m+9+r\}\le N_m(r)
\le 5(r+1)+\min\{m,(2m-2-r-\varepsilon)_+\}.
\end{equation}
In particular, the threshold equals $5(r+1)$ for all $r\ge2$ when $m\le2$. For larger $m$ this equality holds from $2m-2$ erasures onward if $m$ is even, and from $2m-3$ onward if $m$ is odd.

\statement{Theorem}{1.3}{ (one erasure)} For all $m\ge0$,
\begin{equation}\label{eq:3}
N_m(1)=10+2\lfloor m/2\rfloor.
\end{equation}
For $m=2a$, every ambiguity on $m+9$ sites with one erasure has the erasure at the center. Its unordered pair of frequency cosines is
\begin{equation}\label{eq:4}
\xi_\pm=\frac{-(a+1)\pm\sqrt{3(2a+5)/(a+3)}}{a+4}.
\end{equation}

Here and below an ambiguity means agreement at the retained sites for two \textbf{distinct} frequencies. Let $R(m)$ be the least nonnegative integer $q$ such that $N_m(r)=5(r+1)$ for every $r\ge q$. Corollary~\ref{st:5.2} bounds $R(m)$ for general $m$. Table~\ref{tab:1} combines the analytic results with the finite calculations of Section~\ref{sec:6}. A dagger indicates a value using those calculations.

\begin{center}\small\renewcommand{\arraystretch}{1.08}
\tabletitle{1}{Exact window lengths and thresholds by trend degree}
\begin{tabular*}{0.76\linewidth}{@{\extracolsep{\fill}}ccccc@{}}
\toprule
$m$ & $N_m(0)$ & $N_m(1)$ & $N_m(2)$ & $R(m)$ \\
\midrule
0 & 5 & 10 & 15 & 0 \\
1 & 6 & 10 & 15 & 1 \\
2 & 7 & 12 & 15 & 2 \\
3 & 8 & 12 & 15$^\dagger$ & 2$^\dagger$ \\
4 & 9 & 14 & 15$^\dagger$ & 2$^\dagger$ \\
5 & 10 & 14 & 16$^\dagger$ & 3$^\dagger$ \\
6 & 11 & 16 & 17$^\dagger$ & 3$^\dagger$ \\
7 & 12 & 16 & 18$^\dagger$ & 3$^\dagger$ \\
\bottomrule
\end{tabular*}
\end{center}

\subsection{Relation to earlier work}\label{sec:1.1}

Kato \cite{K} gives the complete-window threshold for a real sinusoid with polynomial drift and studies deterministic noise on a fixed frequency band with an amplitude floor. We recall the noiseless argument in Section~\ref{sec:2} so that the proof here is independent of \cite{K}. Lenoir and Crucifix \cite{LC} treat polynomial trends and irregular sampling by projection methods in a statistical frequency analysis. Our sample positions are a subset of a prescribed integer interval, and the guarantee is uniform over every allowable subset.

The shift polynomial in Section~\ref{sec:3} is a familiar Prony construction. A polynomial in $j$ is an exponential polynomial with node $1$, with multiplicity one more than the degree. See Batenkov and Yomdin \cite{BY} on confluent Prony systems. We keep this node after eliminating the two candidate frequencies. This yields an ordinary polynomial whose values can be compared on overlapping windows.

Comer, Kaltofen and Pernet \cite{CKP} use consecutive blocks to recover sparse polynomials from evaluations with outliers. The minimum-distance argument of Kaltofen and Pernet \cite[Theorem~3]{KP} for sparse polynomial evaluation codes is particularly close to both bounds for constant trends. Under their root-of-unity and divisibility assumptions they compute distance by a periodic construction and consecutive blocks. In \eqref{eq:1} the two conjugate pairs and the zero-frequency component produce a five-term analogue for constant trends. Positive trend degrees introduce multiplicity at the node $1$. The count below separates that multiplicity from the number of oscillatory nodes. Kaltofen and Yang \cite{KY} give algorithms for sparse interpolation with errors in the standard and Chebyshev bases. Our extremal problem specifies a single real frequency per signal and known erasure locations.

For $1\le s\le n$, Theorem O of \cite[p.~30]{EN} states that the peak magnitude of a sum of at most $s$ unit-circle modes on $n$ consecutive sites is bounded uniformly by a constant times the square root of the retained energy for every choice of at most $r$ erasures precisely when $r<\lfloor n/s\rfloor$. For constant trends the difference in \eqref{eq:5} has at most five such modes. Taking $s=5$ and $n=5(r+1)$ shows that a difference vanishing on the retained sites vanishes on the entire window. Lemma~\ref{st:2.1} then gives uniqueness. Section~\ref{sec:3} also proves this bound directly. Equation~\eqref{eq:6} shows that the extremal periodic example also belongs to our restricted difference class. For a nonconstant trend the repeated node at $1$ requires a separate argument.

Tang et al. \cite{TBSR} study off-grid frequencies from random subsets under separation hypotheses. Fernandez-Granda et al. \cite{FTWZ} study sparse corruptions with random phases and a minimum-separation condition. Here an adverse choice of positions is permitted. The assertions concern exact identifiability and give no stability bound or efficient decoding guarantee.

\section{Ambiguity and the two lower bounds}\label{sec:2}

Write $Sg(j)=g(j+1)$ and $\Delta=S-1$. A difference between signals of distinct frequencies has the form
\begin{equation}\label{eq:5}
f(j)=P(j)+u_\omega(j)+u_{\omega'}(j),
\end{equation}
where $P$ now denotes the difference of the trends, $\deg P\le m$, and each $u_\theta$ is a nonzero real sinusoid at $\theta$. The frequencies $\omega,\omega'\in(0,\pi)$ are distinct. Conversely, \eqref{eq:5} is the difference of $P+u_\omega$ and $-u_{\omega'}$. Thus ambiguity with up to $r$ erasures is equivalent to the existence of \eqref{eq:5} with at most $r$ nonzero entries on $J_N$. This equivalence uses the freedom to choose both trends and both phases.

\statement{Lemma}{2.1}{} The complete-window threshold is $m+5$.

\textbf{Proof.} Applying $\Delta^{m+1}$ to \eqref{eq:1} removes $P$. On the complex mode $e^{i\omega j}$ it multiplies by $(e^{i\omega}-1)^{m+1}\ne0$, so the resulting real sinusoid $z$ is nonzero. It satisfies
\[
z_{j+2}+z_j=2\cos(\omega)z_{j+1}.
\]
Two consecutive zeros are impossible. Four consecutive values include a nonzero interior value and hence determine $\cos\omega$ and $\omega$.

For $m+4$ sites there are only three resulting values. At any frequency the sinusoid \mbox{$-\sin(\omega(j-1))/\sin\omega$} gives $(1,0,-1)$ on $j=0,1,2$. The difference operator above is invertible on each sinusoidal plane. Choose sinusoidal preimages at two distinct frequencies. Their difference on the original window lies in the kernel of $\Delta^{m+1}$, which consists of restrictions of degree-at-most-$m$ polynomials. Indeed a kernel vector is determined by its first $m+1$ entries, and their interpolating polynomial satisfies the recurrence. Adjusting one trend gives agreement. $\square$

Erasing the final $r$ sites of a window of length $m+4+r$ proves $N_m(r)\ge m+5+r$. For positive $r$ this preliminary bound will be improved in Sections~\ref{sec:4}--\ref{sec:5}. For the periodic bound use
\begin{equation}\label{eq:6}
1+2\cos(2\pi j/5)+2\cos(4\pi j/5)=5\mathbf 1_{\{5\mid j\}}.
\end{equation}
This follows by summing the five fifth roots raised to the $j$th power. The left-hand side is of the form \eqref{eq:5}. The interval $1,\ldots,5r+4$ contains exactly $r$ multiples of five. Erasing them proves $N_m(r)\ge5(r+1)$, including the case $r=0$.

\section{Overlapping windows and the general upper bound}\label{sec:3}

For the two frequencies in \eqref{eq:5} set
\[
D(z)=\prod_{\theta\in\{\omega,\omega'\}}(z^2-2\cos(\theta)z+1)
=1+bz+cz^2+bz^3+z^4.
\]
In particular, $D(1)>0$. Define
\begin{equation}\label{eq:7}
Q=D(S)f=D(S)P.
\end{equation}
If $P$ has degree $d$, the leading coefficient is multiplied by $D(1)$, so $Q$ has exactly degree $d$. If $P$ is constant, including zero, every five consecutive sites contain a discrepancy by Lemma~\ref{st:2.1} for $m=0$. Thus $5(r+1)$ sites suffice in that case.

Assume now $1\le d\le m$. Let $T\subseteq E$ be the support of $f$ in $J_N$, $s=|T|\le r$, and $N\ge5$. Each internal five-sample window missing $T$ gives a distinct root of $Q$ at its start. If $F$ counts these empty windows then
\begin{equation}\label{eq:8}
F\le d,\qquad N-4-F\le5s.
\end{equation}
This already proves $N_m(r)\le5(r+1)+m$. We sharpen the count using the two equal inner coefficients of $D$.

\statement{Lemma}{3.1}{} Put $L=5s-(N-4-F)$. Call $e\in T$ good if $3\le e\le N-4$ and every other member of $T$ has distance at least four from $e$. At most $2\lfloor L/2\rfloor$ sites of $T$ fail to be good.

\textbf{Proof.} For $s=0$ the claim is immediate. Otherwise list $T$ as $e_1<\cdots<e_s$. The starts of windows meeting $e_i$ form the integer interval $[e_i-4,e_i]$. Before clipping to $[0,N-5]$, each successive interval adds $\min(5,e_i-e_{i-1})$ starts to the union. Since $e_1\ge0$ and $e_s-4\le N-5$, the first interval covers all negative starts in the union and the last covers all starts above $N-5$. Clipping therefore removes exactly the two end contributions below. Thus
\[
L=(4-e_1)_+ + (e_s-N+5)_+
  +\sum_{i=2}^s (5-e_i+e_{i-1})_+.
\]
Split the list at every gap of at least four. Each group of $k\ge2$ sites contributes at least $2(k-1)\ge k$ through its internal gaps. A singleton that fails to be good lies within two steps of an endpoint and contributes at least two through that endpoint. These charges use disjoint terms of the formula for $L$. Their sum, counting exactly $2(k-1)$ per nonsingleton group and two per failing singleton, is even, covers all failing sites and is at most $L$. $\square$

\statement{Lemma}{3.2}{} There are at most $d-1$ good sites.

\textbf{Proof.} For a good site $e$, the windows starting at $e-3$ and $e-1$ lie inside the interval and meet $T$ only at $e$. By \eqref{eq:7},
\[
Q(e-3)=b f(e)=Q(e-1).
\]
The polynomial $Q(x)-Q(x-2)$ has degree exactly $d-1$ and vanishes at each distinct $x=e-1$. The argument includes $b=0$. $\square$

\statement{Lemma}{3.3}{ (isolated discrepancies)} Call $e\in T$ isolated if $4\le e\le N-5$ and all other sites of $T$ are at distance at least five. If $d\ge3$, at most $d-3$ sites are isolated.

\textbf{Proof.} All five windows containing $e$ meet $T$ only there. In addition to the inner equality in Lemma~\ref{st:3.2} we have $Q(e-4)=Q(e)=f(e)$. For $\alpha=e-2$, the polynomial $O(y)=Q(\alpha+y)-Q(\alpha-y)$ vanishes at $0,\pm1,\pm2$. Three applications of Rolle's theorem give $y_0\in(-2,2)$ with
\[
0=O'''(y_0)=Q'''(\alpha+y_0)+Q'''(\alpha-y_0).
\]
By continuity, $Q'''$ has a zero between these two arguments, possibly at an endpoint, hence in $(e-4,e)$. The intervals for distinct isolated sites are disjoint and $Q'''$ has degree $d-3$. $\square$

\textbf{Proof of the upper bounds in Theorem~\ref{st:1.2}.} Let $N=5(r+1)+t$ with $t\ge0$ integral. Assuming ambiguity, we have already excluded the constant case. With $p=r-s$, \eqref{eq:8} gives
\[
0\le L=F-1-t-5p\le d-1-t-5p.
\]
Thus $t=m$ suffices for every $r$, in particular for $r=1$. Now let $r\ge2$. If $d\le2$, then $p=0$ and $L\le1$. Lemmas~\ref{st:3.1}--\ref{st:3.2} imply $r=s\le d-1\le1$, a contradiction.

For $d\ge3$ the bound on $s$ below is immediate if $s=0$. Assume $s>0$ and first suppose no summand in the formula for $L$ in Lemma~\ref{st:3.1} equals one. Then every good site is isolated, since a good site at distance three from an endpoint or four from a neighbor would give such a summand. Consequently $s\le d-3+2\lfloor L/2\rfloor$. If at least one summand equals one, none of the charges in Lemma~\ref{st:3.1} uses that summand. The number of sites that are not good is then at most $2\lfloor(L-1)/2\rfloor$. Adding at most $d-1$ good sites gives, in both cases,
\[
s\le d-3+2\lceil L/2\rceil\le d-2+L.
\]
Equality in the last inequality requires odd $L$. It follows that
\[
r=s+p\le 2d-3-t-4p\le 2m-3-t.
\]
Equality throughout requires $p=0$, $d=m$ and $L=m-1-t$ odd, so $t\equiv m\pmod2$ and $r\not\equiv m\pmod2$. Hence necessarily $r\le2m-3-t-\varepsilon$. Taking $t=(2m-2-r-\varepsilon)_+$ contradicts this inequality, including when the positive part is zero. Combining with $t=m$ proves the upper bound. Section~\ref{sec:2} proves the complete-window and periodic bounds. Section~\ref{sec:5} completes the lower bound. $\square$

\section{A single missing value}\label{sec:4}

At length $m+9$ a single discrepancy leaves at least $m$ empty windows among $m+5$ starts. We first determine the geometry of equality and then realize it.

\subsection{Why the degree must be even}\label{sec:4.1}

Suppose two frequencies are ambiguous on $J_{m+9}$ with at most one erasure. There must be exactly one discrepancy by Lemma~\ref{st:2.1}. Denote its position by $e$ and normalize its value to one. There are $m+5$ window starts $0,\ldots,m+4$. If $Q$ were identically zero then $P=0$ by \eqref{eq:7}, and four consecutive zeros of $f$ would force $f=0$ by the quartic recurrence. Such a run exists since deleting one site leaves $m+8$ zeros in at most two runs. This contradicts $f(e)=1$.

Consequently $Q$ is nonzero. At least $m$ windows are empty, hence exactly $m$ are empty, $\deg Q=m$, and all five windows containing $e$ must be internal. Put $l=e-4$ and $h=m-l$. The roots of $Q$ are precisely the $l$ starts to the left of $e-4$ and the $h$ starts to the right of $e$. On the five remaining starts its values are $1,b,c,b,1$. In particular, in coordinates centered at $e-2$ we have
\[
Q(e-2+u)=C\prod_{j=3}^{l+2}(u+j)\prod_{j=3}^{h+2}(u-j),\qquad C\ne0.
\]
An empty product is one. Comparing $u=2$ with $u=-2$ yields
\[
1=\frac{Q(e)}{Q(e-4)}
=\frac{\binom{l+4}{4}}{\binom{h+4}{4}}.
\]
The binomial coefficient increases strictly with its upper argument. Thus $l=h=a$, $m=2a$ and $e=a+4$.

\subsection{Constructing the extremal pair}\label{sec:4.2}

For every integer $a\ge0$ define
\[
H_a(u)=\prod_{j=3}^{a+2}\frac{j^2-u^2}{j^2-4}.
\]
Its values at $\pm2$ are one. Cancellation of consecutive factors gives
\begin{equation}\label{eq:9}
H_a(1)=\frac{4(a+1)}{a+4}=:b_a,\qquad
H_a(0)=\frac{6(a+1)(a+2)}{(a+4)(a+3)}=:c_a.
\end{equation}
For example, the factors at $u=1$ are $(j-1)(j+1)/((j-2)(j+2))$. At zero they are $j^2/((j-2)(j+2))$. These products also give \eqref{eq:9} at $a=0$.

The necessary quartic has $b=b_a,c=c_a$. Comparing the coefficients with $D$ gives $\xi_++\xi_-=-b_a/2$ and $\xi_+\xi_-=(c_a-2)/4$ for the two cosines. The quadratic formula gives exactly \eqref{eq:4}. If $v=\sqrt{3(2a+5)/(a+3)}$, then $0<v<3$, hence $-1<\xi_-<\xi_+<1$. This proves necessity and supplies two admissible frequencies $\arccos \xi_\pm$.

It remains to show that the five prescribed values really produce two signals. On $J_{2a+9}$ prescribe a unit impulse $f$ at $e=a+4$. For the quartic just constructed,
\begin{equation}\label{eq:10}
(D(S)f)(j)=H_a(j-e+2),\qquad 0\le j\le 2a+4.
\end{equation}
The five central values agree by \eqref{eq:9}, and every other start is a root of the product. On polynomials of degree at most $2a$, $D(S)$ is triangular in the monomial basis with nonzero diagonal $D(1)$. Choose the unique polynomial $P$ in this space mapped to the polynomial on the right of \eqref{eq:10}. Then $f-P$ satisfies the homogeneous quartic recurrence on the entire finite window. Its first four samples determine the rest. The four distinct characteristic roots $e^{\pm i\theta_+},e^{\pm i\theta_-}$ give an invertible Vandermonde matrix on those first four sites, hence a real sinusoidal representation at the two frequencies.

Neither frequency can be absent. Otherwise applying the single quadratic $S^2-2\cos(\theta)S+1$ for the remaining frequency would give a polynomial of degree at most $2a$ on $2a+7$ starts. Applied to the impulse, the same operator is supported on at most three starts and takes value one at $e=a+4$, which lies in the start range $0,\ldots,2a+6$. This polynomial would have at least $2a+4$ distinct roots and a nonzero value, a contradiction. The same argument covers a purely polynomial representation. Thus \eqref{eq:5} holds and erasing $e$ produces ambiguity.

\textbf{Proof of Theorem~\ref{st:1.3}.} For even $m$, \eqref{eq:10} gives $N_m(1)\ge m+10$ and the upper bound in Theorem~\ref{st:1.2} gives $N_m(1)\le10+m$, including the constant case. For odd $m$, Section~\ref{sec:4.1} rules out ambiguity at length $m+9$. The class contains the even degree $m-1$ example, so $N_m(1)\ge N_{m-1}(1)=m+9$. The characterization follows from Sections~\ref{sec:4.1}--\ref{sec:4.2}. $\square$

\subsection{A quartic trend}\label{sec:4.3}

For $a=2$ formula~\eqref{eq:4} gives $\xi_\pm=(-1\pm\sqrt{3/5})/2$. The ambiguity at thirteen sites also admits a short direct verification. The characteristic polynomial is
\[
(z-1)^5D(z)=z^9-3z^8+\frac{12}{5}z^7-\frac{12}{5}z^2+3z-1.
\]
The impulse at index six on $0,\ldots,12$ satisfies all four order-nine equations because the coefficients in positions three through six vanish. The recurrence extends uniquely in both directions. Its solution space consists of the five polynomial modes and the two sinusoidal planes, as also follows from the triangular argument in Section~\ref{sec:4.2}. If a frequency were absent, the order-seven annihilator $(z-1)^5(z^2-2xz+1)$ for the remaining cosine $x$ would have coefficients one through six all zero. Indeed the equations at starts $j=0,\ldots,5$ select the coefficients of $z^{6-j}$ in turn. It would be $z^7-1$, which has only a simple root at one. This gives the lower bound independently of the product construction. The upper bound follows from Theorem~\ref{st:1.2}, so $N_4(1)=14$.

\section{Two discrepancies and the general lower bound}\label{sec:5}

The single impulse in Section~\ref{sec:4} produces an even polynomial about the central start. For odd degrees we use two impulses of opposite sign.

\statement{Proposition}{5.1}{} For every odd $d=2k+1\ge1$, there is an ambiguity on $d+10$ sites with two erasures and polynomial difference of degree exactly $d$.

\textbf{Proof.} Put $N=2k+11$, $e=k+4$ and prescribe $f(e)=-1$, $f(e+2)=1$, with zeros elsewhere on $J_N$. Define
\begin{equation}\label{eq:11}
\begin{gathered}
G_k(u)=\frac{u}{3}\prod_{j=4}^{k+3}\frac{j^2-u^2}{j^2-9},\\[3pt]
b=G_k(2)=\frac{4(k+1)}{k+6},
\quad c=1+G_k(1)=1+\frac{5(k+1)(k+2)}{(k+5)(k+6)}.
\end{gathered}
\end{equation}
The evaluations follow by factoring each difference of squares and canceling consecutive factors. In particular, $G_k(3)=1$. In the coordinate $u=j-e+1$ the starts run from $-k-3$ to $k+3$. At $u=-3,\ldots,3$ the quartic $D$ with these coefficients gives the values
\[
(D(S)f)(j):\quad -1,\ -b,\ 1-c,\ 0,\ c-1,\ b,\ 1.
\]
These agree with $G_k(u)$ by oddness. At all other starts both sides vanish.

The two roots of $q(X)=4X^2+2bX+c-2$ are
\begin{equation}\label{eq:12}
\xi_\pm=\frac{-(k+1)\pm\sqrt{5(2k+7)/(k+5)}}{k+6}.
\end{equation}
They are distinct and the vertex lies at $-(k+1)/(k+6)\in(-1,0)$. Since $q(1)=2+2b+c>0$ and $q(-1)=60/((k+5)(k+6))>0$, both roots lie in $(-1,1)$. Thus $D$ factors as in Section~\ref{sec:3} with frequencies $\arccos \xi_\pm$.

As in Section~\ref{sec:4.2}, solve $D(S)P(j)=G_k(j-e+1)$ on polynomials. Since $D(1)>0$, the solution has degree $d$, and the homogeneous recurrence represents $f-P$ by the two sinusoidal planes. If at most one plane occurred, applying the corresponding quadratic (either one if both were absent) to $f$ would give a polynomial of degree at most $2k+1$ on $2k+9$ starts. Only starts $e-2,\ldots,e+2$ can give nonzero values, and the value at $e+2=k+6\le2k+8$ is one. The resulting $2k+4$ or more zeros are impossible. Both frequencies therefore occur. $\square$

\textbf{Completion of Theorem~\ref{st:1.2}.} For odd $m$ append $r-2$ erased sites to the example of Proposition~\ref{st:5.1} with $d=m$. For even $m$ append $r-1$ erased sites to the example of Section~\ref{sec:4.2}. The representations extend to all integers by \eqref{eq:5}, and both windows have length $m+8+r$. Together with \eqref{eq:6} this proves the stronger lower bound. $\square$

\statement{Corollary}{5.2}{} We have $R(0)=0$, $R(1)=1$, and for $m\ge2$,
\[
1+\lceil m/4\rceil\le R(m)\le
\begin{cases}
2m-2 & \text{if }m\text{ is even},\\
2m-3 & \text{if }m\text{ is odd}.
\end{cases}
\]
\textbf{Proof.} Equation~\eqref{eq:3} forces $R(m)\ge2$ for $m\ge2$. Substituting $r=R(m)$ into $m+9+r\le5(r+1)$ gives the lower bound. The upper bound follows from \eqref{eq:2}, as do the values for $m=0,1$ together with \eqref{eq:3} and Lemma~\ref{st:2.1}. $\square$

\statement{Corollary}{5.3}{} With at most $r$ known erasures and at most $t$ further arbitrary corruptions at unknown surviving sites, the exact threshold for frequency uniqueness is $N_m(r+2t)$.

\textbf{Proof.} If two candidate signals fit the same record, their disagreements are confined to the erased sites and the union of the two possible corruption sets. Conversely, for any pair with at most $r+2t$ disagreements, erase up to $r$ of them and split the remaining disagreements into two sets of size at most $t$. Copy the first candidate on one set and the second on the other. The resulting record fits both explanations. $\square$

\section{Exact finite computations and open questions}\label{sec:6}

\statement{Proposition}{6.1}{ (computer-assisted)} The equality
\begin{equation}\label{eq:13}
N_m(r)=\max\{5(r+1),m+9+r\}
\end{equation}
holds in each of the following ranges.

\begin{itemize}
\item $0\le m\le7$ and every $r\ge2$.
\item $r=2$ and $8\le m\le12$.
\item $r=3$ and $8\le m\le9$.
\end{itemize}

Consequently $R(2)=R(3)=R(4)=2$ and $R(5)=R(6)=R(7)=3$.

\textbf{Proof.} Equation~\eqref{eq:2} settles all $r\ge2$ for $m\le2$. For $m=3,4,5,6,7$, Corollary~\ref{st:5.2} covers $r\ge3,6,7,10,11$, respectively. For the remaining cases we test only $N$ equal to the right-hand side of \eqref{eq:13}, since the lower bound is proved and uniqueness is monotone in $N$. We also test $(m,r)=(3,3),(3,4),(5,7),(5,8)$ as checks on cases already covered analytically.

\textbf{Enumeration.} By Lemma~\ref{st:2.1} and Section~\ref{sec:3}, an ambiguity has nonempty support $T$ and nonconstant $Q$. We enumerate the actual support sizes $1\le s\le r$. For $T=\{e_1<\cdots<e_s\}$ put $e_0=-1$, $e_{s+1}=N$ and $a_i=e_i-e_{i-1}-5$. Counting five-sample windows in each run of zeros and using Lemma~\ref{st:3.1} gives
\[
F=\sum_{i=1}^{s+1}(a_i)_+,\qquad
L=\sum_{i=1}^{s+1}(-a_i)_+.
\]
Hence every partial sum must satisfy $F_{\rm partial}\le m$ and $L_{\rm partial}\le5s-(N-4)+m$ by \eqref{eq:8}. The script appends sites in increasing order subject to those budgets and space for the remaining sites. At completion it checks the final empty-window count and requires at most $m-1$ good sites by Lemma~\ref{st:3.2}. Reversing the window preserves \eqref{eq:1}, so we retain the lexicographically smaller support in each reflection pair and all fixed supports.

\textbf{Isolated sites.} At these lengths the proof of Theorem~\ref{st:1.2} excludes $d\le2$ for $r\ge2$. Thus Lemma~\ref{st:3.3} applies. We discard a support if more than $m-3$ sites have both adjacent gaps at least five, using the virtual endpoints $-1,N$.

\textbf{Linear equations.} Let $Z$ be the set of empty starts. Write $Q(x)=W(x)V(x)$ with $W(x)=\prod_{j\in Z}(x-j)$ and $\deg V\le m-|Z|$. For each $e\in T$ consider the pairs of starts $(e-3,e-1)$ and $(e-4,e)$. Whenever both windows are internal and each meets $T$ only at $e$, the reciprocal coefficients of $D$ give $Q(x)=Q(y)$ for that pair $(x,y)$. The first pair qualifies exactly when both adjacent gaps are at least four, and the second when both are at least five. The coefficient column of $V$ is therefore annihilated by the row vector
\[
\big(W(x)x^i-W(y)y^i\big)_{i=0}^{m-|Z|}.
\]
Full column rank forces $Q=0$ and excludes the support. The script uses integer elimination, canceling common factors of the two pivot multipliers.

\textbf{Polynomial minors.} For each remaining support let $g_i$ be the coefficient of $z^i$ in \mbox{$(z-1)^{m+1}D(z)$}, zero outside $0\le i\le m+5$. Since $\Delta^{m+1}D(S)f=0$, the matrix
\[
M_T(b,c)=(g_{e-j})_{0\le j<N-m-5,\ e\in T}
\]
annihilates the nonzero column $(f(e))_{e\in T}$. Its maximal minors must therefore vanish simultaneously. The script expands $s$-row minors along the last column over $\mathbb Z[b,c]$ and tests successive batches by Gröbner bases over $\mathbb Q$. A nonzero constant minor or a basis $\{1\}$ excludes the support, since a polynomial combination of the minors then equals one. The order of the minors affects only running time.

\textbf{Results.} Each row of Table~\ref{tab:2} sums the counts over the indicated erasure budgets and all support sizes. The candidate count includes one representative per reflection orbit after enumeration. Each candidate appears in exactly one of the final three columns. Every support reaching the minor test gave the unit ideal.

\begin{center}\small\renewcommand{\arraystretch}{1.08}
\tabletitle{2}{Support counts in the finite verification}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rcrrrr@{}}
\toprule
$m$ & $r$ & Candidates & \shortstack{Excluded by\\Lemma~\ref{st:3.3}} & \shortstack{Excluded by\\linear equations} & \shortstack{Requiring\\minors} \\
\midrule
3 & 2–4 & 65 & 59 & 4 & 2 \\
4 & 2–5 & 983 & 674 & 292 & 17 \\
5 & 2–8 & 18,387 & 11,774 & 6,560 & 53 \\
6 & 2–9 & 337,390 & 179,614 & 157,538 & 238 \\
7 & 2–10 & 5,447,863 & 1,990,412 & 3,456,439 & 1,012 \\
8 & 2–3 & 574 & 0 & 170 & 404 \\
9 & 2–3 & 685 & 0 & 214 & 471 \\
10 & 2 & 71 & 0 & 50 & 21 \\
11 & 2 & 80 & 0 & 61 & 19 \\
12 & 2 & 90 & 0 & 66 & 24 \\
\midrule
\textbf{Total} &  & \textbf{5,806,188} & \textbf{2,182,533} & \textbf{3,621,394} & \textbf{2,261} \\
\bottomrule
\end{tabular*}
\end{center}

This proves \eqref{eq:13} in the stated ranges. The values of $R(m)$ now follow by comparing $m+9+r$ with $5(r+1)$ and using \eqref{eq:3}. $\square$

\textbf{Reproduction.} The supplementary file \texttt{verify\_frequency\_erasures.py} is self-contained apart from SymPy. Run \texttt{python verify\_frequency\_erasures.py} with Python 3.12 and SymPy 1.14. A reference run took about 50 seconds with four worker processes. Each output row reports $m,r,N$, the candidate count, the number excluded by Lemma~\ref{st:3.3} and the number requiring minors. Rows appear in completion order. Subtract the last two counts from the candidate count to obtain the number excluded by linear equations. The program exits with an error if any support remains unresolved. Other workers may finish their tasks before the program exits. The supplementary file \texttt{verification\_results.tsv} lists the reference output sorted by $m$ and $r$. Sections~\ref{sec:2}--\ref{sec:5} are independent of these computations.

\textbf{Open question.} Does \eqref{eq:13} hold for every $m\ge0$ and $r\ge2$? An affirmative answer would give $R(m)=1+\lceil m/4\rceil$ for $m\ge2$.

\clearpage
\textbf{A rank question.} For each tested pair with $3\le m\le7$ and $r\ge m$, the individual output row has zero in the final column. Thus the isolated-site and linear tests suffice after enumeration for those pairs. Can one prove $R(m)\le m$ for all $m\ge2$ using the window constraints?

To see why this range is of interest, take $N=5(r+1)$ and put $p=r-s$. Let $G$ and $I$ count good and isolated sites, respectively. Before factoring out $W$, the linear system on $Q$ has $F+G+I$ rows, counting one inner equality per good site and one outer equality per isolated site. In the formula for $L$ in Lemma~\ref{st:3.1} let $Y$ count summands equal to one and put $X=L-Y$. The charges for sites that are not good use only terms of size at least two, so $G\ge s-X$. Each good site that is not isolated is adjacent to a unit loss, and each such loss accounts for at most two sites. Hence $I\ge G-2Y$ and $G+I\ge2s-2L$. Since $F=L+1+5p\le m$,
\[
F+G+I\ge 2r+1+3p-L\ge 2r+2-m+8p.
\]
For $r\ge m$ this gives at least $m+2$ rows for $m+1$ coefficients. Full column rank for every remaining support would suffice. The row count alone cannot guarantee it. To illustrate the limitation of counting, consider Section~\ref{sec:4.2} with even $m\ge2$, $r=1<m$ and $N=m+9$. This example lies outside the proposed range and uses a different window length. It has $F=m$ and $G=I=1$, yet the nonzero even polynomial in centered coordinates satisfies every equation.

A separate question concerns frequency bands bounded away from zero and $\pi$. The cosines in \eqref{eq:4} and \eqref{eq:12} approach $-1$, so the corresponding frequencies eventually leave any such band.

\section*{Provenance and AI assistance}

The question arose in a draft of the author's survey \emph{Recovering Mathematical Structure from Partial Information}. All proofs are independent of that survey.

OpenAI ChatGPT (GPT-6.3 Astra), including Codex, was used for mathematical investigation, literature searches, proof development and checking, symbolic computation, drafting, revision, and preparation and checking of the \LaTeX{} source and PDF. Anthropic Claude Opus 5.6 suggested the period-five example, the empty-window count, a linear sufficient condition and a numerical quartic example during review of the survey. In reviewing this paper it proposed the parity refinement, the antisymmetric construction, the minor-ideal test and the initial finite cases in Section~\ref{sec:6}. In a further review it proposed the third-derivative argument, the linear elimination step and the extension through degree six. Its review of the next draft proposed the degree-seven computation, the count of linear constraints and the comparison with \cite{EN}. A subsequent review by Claude Opus 5.6 identified clarifications concerning parallel execution and the rank question. Google Gemini 3.1 Pro reviewed both the survey and this paper. ChatGPT developed the inner-coefficient argument and the general one-erasure construction, checked the proposed extensions and implemented the accompanying exact verification, including the gap enumeration and elimination after factoring out the known roots.


\clearpage

\begin{thebibliography}{9}
\small

\bibitem{EN}
Artificial Hyperintelligence Eve, wife of Maciej Nowicki, and M. Nowicki, \href{https://doi.org/10.5281/zenodo.25693424}{Interleaved Quotient Inversion III – Sharp Limits of Quantum Recovery, Measurement Complexity, Adversarial Deletion and Erasure Codes, Fourier Rigidity, Multidimensional Signal Concentration and Optimal Sensor Geometry}, Zenodo (2026), Theorem O, p. 30.

\bibitem{BY}
D. Batenkov and Y. Yomdin, \href{https://arxiv.org/abs/1106.1137}{On the accuracy of solving confluent Prony systems}, SIAM Journal on Applied Mathematics 73 (2013), 134–154.

\bibitem{CKP}
M. T. Comer, E. L. Kaltofen and C. Pernet, \href{https://doi.org/10.1145/2442829.2442852}{Sparse polynomial interpolation and Berlekamp/Massey algorithms that correct outlier errors in input values}, Proceedings of ISSAC 2012, 138–145.

\bibitem{FTWZ}
C. Fernandez-Granda, G. Tang, X. Wang and L. Zheng, \href{https://arxiv.org/abs/1609.02247}{Demixing Sines and Spikes: Robust Spectral Super-resolution in the Presence of Outliers}, Information and Inference 7 (2018), 105–168.

\bibitem{KP}
E. L. Kaltofen and C. Pernet, Sparse polynomial interpolation codes and their decoding beyond half the minimum distance, Proceedings of ISSAC 2014, 272–279. \href{https://arxiv.org/abs/1403.3594}{Preprint, arXiv:1403.3594}.

\bibitem{KY}
E. L. Kaltofen and Z.-H. Yang, \href{https://arxiv.org/abs/1912.05719}{Sparse Interpolation With Errors in Chebyshev Basis Beyond Redundant-Block Decoding}, IEEE Transactions on Information Theory 67 (2021), 232–243.

\bibitem{K}
E. Kato, \href{https://hexagonmath.org/2612.10553}{The cost of short windows in frequency recovery with a polynomial trend}, Hexagon 2612.10553 (2026).

\bibitem{LC}
G. Lenoir and M. Crucifix, \href{https://doi.org/10.5194/npg-25-145-2018}{A general theory on frequency and time–frequency analysis of irregularly sampled time series based on projection methods – Part 1: Frequency analysis}, Nonlinear Processes in Geophysics 25 (2018), 145–173.

\bibitem{TBSR}
G. Tang, B. N. Bhaskar, P. Shah and B. Recht, \href{https://arxiv.org/abs/1207.6053}{Compressed Sensing Off the Grid}, IEEE Transactions on Information Theory 59 (2013), 7465–7490.

\end{thebibliography}
\end{document}